\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip22\p@}{}{}
\makeatother
\usepackage{lmodern,amssymb,mathtools,booktabs,tabularx,array,enumitem,needspace,microtype,tikz,xurl}
\usepackage[textwidth=157mm,textheight=239mm,centering]{geometry}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds}
\definecolor{ink}{HTML}{173B59}
\definecolor{sea}{HTML}{00726B}
\definecolor{rust}{HTML}{A13B1D}
\definecolor{mist}{HTML}{E8F3F4}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,linktoc=all,bookmarksnumbered=true]{hyperref}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\result}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resultproof}[1]{\hyperref[#1]{\textit{proof}}}

\newcommand{\panel}[1]{{\sffamily\bfseries\color{ink}#1}}
\newcommand{\figcap}[2]{\par\smallskip\refstepcounter{figure}\label{#1}\noindent\small\textsc{Figure \thefigure.} #2\par}
\newcommand{\C}{\mathbb C}

\newcommand{\F}{\mathbb F_2}
\newcommand{\slie}{\mathfrak{sl}_2}
\newcommand{\spm}{\mathfrak{sp}_{2m}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\Op}{\operatorname{Op}}
\newcommand{\nullity}{\operatorname{null}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\one}{\mathbf 1}
\newcommand{\tvec}{\mathbf t}
\newcommand{\tall}{\prod_{v\in V}t_v^2}
\newcommand{\roots}{\mathcal R}

\title[Oscillator weights in every symplectic rank]{Graph extensions of oscillator weight systems\\ in every symplectic rank}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Graph extensions of oscillator weight systems in every symplectic rank},pdfsubject={Oscillator weights in every symplectic rank},pdfkeywords={Oscillator weights in every symplectic rank}}
\begin{document}
\begin{abstract}
We extend the oscillator weight system of $\mathfrak{sp}_{2m}$ to a multiplicative four-term invariant of all graphs. A signed induced-subgraph polynomial raised to the power $-2m$ gives the extension by coefficient extraction. At rank one this recovers the solution of Fomichev, Karev, Pavutnitskiy and Usanov's Conjecture~4.1 at $c=-3/32$. We prove their Pauli vertex recurrence in arbitrary degree and use their obstruction certificate to classify the commutative Casimir coefficient algebras admitting a graph extension.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\par\removelastskip
\endgroup
\smallskip
\begin{center}
\textsc{Table of results}\par\smallskip
\begingroup\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.264\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.205\linewidth}@{}}
\toprule
\panel{Hypotheses}&\panel{Conclusion}&\panel{Result / proof}\\
\midrule
$\mathfrak{sp}_{2m}$, $m\ge1$ & A graph formula in every symplectic rank & \result{thm:ranks}{Thm.}, \resultproof{pr:ranks}\\
A vertex of positive degree & Pauli recurrence in Conjecture 3.1 & \result{thm:pauli}{Thm.}, \resultproof{pr:pauli}\\
Casimir over a complex algebra & The extension ideal is generated by one quartic & \result{thm:ideal}{Thm.}, \resultproof{pr:ideal}\\
\bottomrule
\end{tabularx}
\endgroup
\end{center}
\medskip
\noindent\begin{minipage}{\linewidth}\centering

\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node at (1.38,3.48) {\panel{Endpoint order}};
\node at (6.5,3.48) {\panel{Signed subsets}};
\node at (11.85,3.48) {\panel{Oscillator at rank one}};
\foreach \i in {0,1}{
 \begin{scope}[shift={(1.38,{2.5-1.62*\i})}]
 \draw[ink!55] (0,0) circle(.64);
 \ifnum\i=0
 \draw[sea,very thick] (135:.64)--(45:.64) node[right] {$s$};
 \draw[rust,very thick] (225:.64)--(315:.64) node[right] {$t$};
 \else
 \draw[sea,very thick] (135:.64)--(315:.64) node[right] {$s$};
 \draw[rust,very thick] (225:.64)--(45:.64) node[right] {$t$};
 \fi
 \foreach \a in {45,135,225,315}\fill[ink] (\a:.64) circle(1.6pt);
 \end{scope}
}
\draw[ink!60,->] (2.55,2.5)--(3.23,2.5);
\draw[ink!60,->] (2.55,.88)--(3.23,.88);
\foreach \y in {2.5,.88}{
 \fill[sea] (3.75,\y) circle(3pt);
 \fill[rust] (4.55,\y) circle(3pt);}
\draw[ink,thick] (3.86,.88)--(4.44,.88);
\node at (7.25,2.5) {$F=1+s+t\textcolor{sea}{+st}$};
\node at (7.25,.88) {$F=1+s+t\textcolor{rust}{-st}$};
\node[fill=mist,rounded corners,inner sep=5pt] at (11.85,2.5) {$[s^2t^2]\,F^{-2}=9$};
\node[fill=mist,rounded corners,inner sep=5pt] at (11.85,.88) {$[s^2t^2]\,F^{-2}=57$};
\end{tikzpicture}
\figcap{fig:cross}{One crossing changes the sign of just one monomial. This is the Pfaffian sign of the chosen chords. At symplectic rank $m$ the same polynomial is raised to $-2m$. The displayed coefficients become Killing-form weights after division by $32^2$ at rank one.}
\end{minipage}\par\clearpage
\section{One polynomial for all ranks}
A Lie algebra weight system evaluates a diagram by multiplying operators in endpoint order. The intersection graph retains only the pairs of chords that cross. Can the value be recovered by a four-term invariant on \emph{every} graph? For oscillator representations of the symplectic Lie algebras, the answer is yes. Figure~\ref{fig:cross} shows how the sign of an induced subgraph remembers precisely the part of the order that enters the calculation.

Bhattacharjee and Bhattacharya~\cite[Theorem 1.3]{BB} proved the rank-one extension using a signed two-subset sum at $-2$ and a Weyl supertrace. We recover the same invariant by a chord Pfaffian identity. The determinant in a formal Gaussian contraction raises the Pfaffian to the power $-2m$, giving a common formula for all ranks. The positive integral specializations also yield the Pauli recurrence of Fomichev, Karev, Pavutnitskiy and Usanov~\cite[Conjecture 3.1]{FKPU}.

All graphs are finite, simple and unframed. We impose the four-term
relations, with no one-term relation. For distinct vertices $a,b$, let
$G^{ab}$ toggle the edge $ab$, and let $\widetilde G_{ab}$ toggle each edge
$av$ for which $bv$ is an edge and $v\notin\{a,b\}$. A graph four-term
invariant is a function satisfying
\begin{equation}
 f(G)-f(G^{ab})=f(\widetilde G_{ab})-f((\widetilde G_{ab})^{ab}).
 \label{eq:4T}
\end{equation}
These transformations preserve the vertex set.

For a graph $G=(V,E)$, put
\begin{equation}
 F_G(\tvec)=\sum_{S\subseteq V}(-1)^{|E(G[S])|}\prod_{v\in S}t_v,
 \qquad
 S_z(G)=[\tall]F_G(\tvec)^z.
 \label{eq:family}
\end{equation}
The power is the formal binomial expansion at $\tvec=0$. In particular,
$S_z(G)$ is a polynomial in $z$ with rational coefficients. The constant
term of $F_G$ is one, so negative powers require no convergence assumption.

We normalize the $\slie$ weight system $w(D;c)$ by the Killing form.
For $[H,E]=2E$, $[H,F]=-2F$, $[E,F]=H$, its Casimir tensor and Casimir are
\begin{equation}
 \Omega=\frac14\left(E\otimes F+F\otimes E+\frac12H\otimes H\right),
 \qquad
 c=\frac14\left(EF+FE+\frac12H^2\right).
 \label{eq:killing}
\end{equation}
The center is $\C[c]$. For a chord diagram $D$, denote its intersection
graph by $G(D)$.

\begin{theorem}[Oscillator extension]\label{thm:oscillator}
For every finite graph define
\begin{equation}
 \boxed{\displaystyle
 \xi(G)=\left(-\frac1{32}\right)^{|V|}
 [\tall]F_G(\tvec)^{-2}.}
 \label{eq:xi}
\end{equation}
Then $\xi(\varnothing)=1$, $\xi$ is multiplicative under disjoint union,
and $\xi$ satisfies \eqref{eq:4T}. For every chord diagram $D$,
\begin{equation}
 \xi(G(D))=w(D;-3/32).
 \label{eq:identification}
\end{equation}
\end{theorem}

This proves the assertion of Conjecture 4.1 of Fomichev, Karev, Pavutnitskiy and
Usanov~\cite{FKPU}. Their obstruction certificate excludes every scalar
value outside
\begin{equation}
 \roots=\left\{0,-\frac3{32},\frac38,1\right\}.
 \label{eq:roots}
\end{equation}
The other three values have graph extensions
\cite{FK, YDJ, FKPU}. The consequence below gives the precise coefficient
algebra statement.

Let $\mathcal A$ and $\mathcal G$ be the complex vector spaces of chord
diagrams and graphs modulo their respective four-term relations. Their
products are disjoint union, or connected sum of the supporting circles
for chord diagrams. The intersection-graph map is denoted
$\gamma:\mathcal A\to\mathcal G$. Define
\begin{equation}
 p(c)=c\left(c+\frac3{32}\right)\left(c-\frac38\right)(c-1),
 \qquad
 \mathcal I=w(\ker\gamma)\subseteq\C[c].
 \label{eq:ideal}
\end{equation}

\begin{theorem}[Obstruction ideal]\label{thm:ideal}
Using the certificate in \cite[Proposition 2.1]{FKPU},
\begin{equation}
 \boxed{\mathcal I=(p(c)).}
 \label{eq:ideal-equality}
\end{equation}
Let $B$ be a commutative unital complex algebra and let $a\in B$.
The specialization $D\mapsto w(D;a)$ extends to a $B$-valued graph
four-term invariant if and only if $p(a)=0$. Whenever this condition
holds, a multiplicative extension exists.
Consequently, $\C[c]/(p)$ is the maximal quotient of $\C[c]$ admitting
such an extension. A fixed complex-linear functional
$L:\C[c]\to\C$ gives an extendable weight system $L(w(D;c))$ if and only if
\begin{equation}
 L(f)=\sum_{r\in\roots}\alpha_r f(r)
 \quad(f\in\C[c])
 \label{eq:linear-classification}
\end{equation}
for constants $\alpha_r\in\C$.
\end{theorem}

The quotient classifies the coefficient algebras. Values outside the image of $\gamma$ may admit more than one choice.
The proof is in Section~\ref{sec:obstruction}.

The formula extends beyond rank one. Write $\rho_m$ for the oscillator
representation of $\spm$ on polynomials in $m$ variables. Let
$w_{m,\mathrm{Kill}}^{\mathrm{osc}}(D)$ be the scalar by which its
Killing-form weight acts in this representation.

\begin{theorem}[All symplectic ranks]\label{thm:ranks}
For every integer $m\ge1$,
\begin{equation}
 \boxed{\displaystyle
 \xi_m(G)=\left(-\frac1{16(m+1)}\right)^{|V|}
 [\tall]F_G(\tvec)^{-2m}}
 \label{eq:rank-formula}
\end{equation}
is a multiplicative graph four-term invariant, and
\begin{equation}
 \xi_m(G(D))=w_{m,\mathrm{Kill}}^{\mathrm{osc}}(D).
 \label{eq:rank-identification}
\end{equation}
For the invariant form $\beta(A,B)=4\tr(AB)$, the corresponding formula
has prefactor $(-1/32)^{|V|}$. In Killing normalization the one-chord value is
$-m(2m+1)/(16(m+1))$.
\end{theorem}

The proof of \eqref{eq:xi} has two distinct requirements. The graph
four-term relation must hold on arbitrary graphs, and the resulting
invariant must agree with the oscillator weight on every chord diagram.
Two-subset labels settle the first requirement for positive integral
parameters and hence polynomially for all parameters. Weyl quantization
settles the second at the negative even parameters. 

For example, the lower row of Figure~\ref{fig:cross} gives
\begin{equation}
 F_{K_2}(s,t)=1+s+t-st,\qquad
 S_{-2}(K_2)=57,\qquad \xi(K_2)=\frac{57}{1024}.
 \label{eq:K2}
\end{equation}
This is $c(c-1/2)$ at $c=-3/32$. A larger set of values is
\begin{center}
\begin{tabular}{lrr}
\toprule
Graph & $S_{-2}(G)$ & $\xi(G)$\\
\midrule
One vertex & $3$ & $-3/32$\\
$K_2$ & $57$ & $57/1024$\\
$P_3$ & $1083$ & $-1083/32768$\\
$K_3$ & $1995$ & $-1995/32768$\\
$C_4$ & $69393$ & $69393/1048576$\\
\bottomrule
\end{tabular}
\end{center}

\section{A polynomial family of graph four-term invariants}

\begin{lemma}[Two-subset expansion]\label{lem:colors}
For every integer $r\ge0$,
\begin{equation}
 S_r(G)=
 \sum_{f:V\to\binom{[r]}2}
 (-1)^{\sum_{uv\in E}|f(u)\cap f(v)|}.
 \label{eq:color-sum}
\end{equation}
For $n=|V|$, the polynomial $S_z(G)$ has degree $2n$ and leading
coefficient $2^{-n}$, with the convention $S_z(\varnothing)=1$.
\end{lemma}
\begin{proof}
Expand $F_G^r$ as a product of $r$ labelled factors. To obtain exponent two
at a vertex $v$, that vertex must be chosen in exactly two factors.
Those two factor indices form $f(v)$. An edge contributes its negative
sign once for each factor containing both its endpoints, which proves
\eqref{eq:color-sum}.

Only powers $(F_G-1)^k$ with $k\le2n$ contribute to the specified
coefficient. The coefficient of $z^{2n}$ comes entirely from the linear
part $\sum_vt_v$ of $\log F_G$, in $\exp(z\log F_G)$. It is $1/(2!)^n$.
\end{proof}

\begin{theorem}\label{thm:4T-family}
For every $z\in\C$, $S_z$ satisfies \eqref{eq:4T}. It is multiplicative
under disjoint union. The assertions also hold as polynomial identities
with $z$ indeterminate.
\end{theorem}
\begin{proof}
First fix an integer $r\ge0$ and use \eqref{eq:color-sum}. For a colouring,
write $A=f(a)$ and $B=f(b)$. The difference between $G$ and $G^{ab}$
contains the factor $1-(-1)^{|A\cap B|}$. Thus only colourings with
$|A\cap B|=1$ contribute.

On these colourings replace the colour at $b$ by $A\mathbin\triangle B$.
This is again a two-element set, and the replacement is an involution.
The colour at $a$ remains $A$. For each other colour $C$, the added
contribution $|A\cap C|$ from this replacement cancels, modulo two, the
contribution from toggling $av$ whenever $bv\in E$. Also
\[
 |A\cap(A\mathbin\triangle B)|\equiv |A\cap B|\pmod2,
\]
because $|A|=2$. This identifies the two differences in \eqref{eq:4T}
term by term. Both sides are polynomials in $r$, so their equality for
all nonnegative integers proves the identity for indeterminate $z$.

If $G$ and $H$ have disjoint vertex sets, then
$F_{G\sqcup H}=F_GF_H$. Coefficient extraction in disjoint variables
proves multiplicativity.
\end{proof}

There is a direct Clifford interpretation of the positive integral
specializations. Let $\gamma_1,\ldots,\gamma_r$ satisfy
$\gamma_i\gamma_j+\gamma_j\gamma_i=2\delta_{ij}$, and set
$X_{ab}=\mathrm i\gamma_a\gamma_b$ for $a<b$. Then $X_{ab}^2=1$, and
\begin{equation}
 X_AX_B=(-1)^{|A\cap B|}X_BX_A
 \quad\left(A,B\in\binom{[r]}2\right).
 \label{eq:clifford}
\end{equation}
Contracting $\sum_{a<b}X_{ab}\otimes X_{ab}$ around a chord diagram
therefore gives $S_r(G(D))$. Pair equal labels in the matrix word. Only the crossing pairs contribute commutation signs. The bivector span is
closed under commutators, and its orthonormal diagonal form is invariant.
The recolouring argument above proves the four-term identity on all graphs, including those without a chord realization.

\section{The Pfaffian identity for a chord word}\label{sec:pfaffian}

Let a chord diagram have $n$ chords and ordered endpoints
$0,1,\ldots,2n-1$. Let $K$ be the $2n\times2n$ skew-symmetric matrix
with $K_{ij}=1$ for $i<j$. For each chord $e=(a_e,b_e)$, with $a_e<b_e$,
put
\begin{equation}
 A(\tvec)_{a_e b_e}=t_e,\qquad
 A(\tvec)_{b_e a_e}=-t_e,
 \label{eq:matching-matrix}
\end{equation}
and set all other entries to zero.

\begin{lemma}[Chord Pfaffian identity]\label{lem:pfaffian}
For every chord diagram,
\begin{equation}
 \frac{\Pf(K^{-1}-A(\tvec))}{\Pf(K^{-1})}=F_{G(D)}(\tvec),
 \qquad
 \det(I-KA(\tvec))=F_{G(D)}(\tvec)^2.
 \label{eq:pfaffian}
\end{equation}
The empty matrices satisfy the same formulas with value one.
\end{lemma}
\begin{proof}
For a nonempty diagram, direct multiplication gives
$K^{-1}=DKD$, where $D_{ii}=(-1)^i$. Every even principal submatrix of
$K$ has Pfaffian one. Expansion in its first row gives an alternating
sum with one more positive term than negative term. Hence, for an even
set $U$ of endpoint indices,
\begin{equation}
 \Pf((K^{-1})_U)=(-1)^{\sum_{i\in U}i}.
 \label{eq:pfaffian-minor}
\end{equation}

Fix a set $S$ of $s$ chords, and let $I$ be their $2s$ endpoints. In the
Pfaffian expansion, the coefficient of $\prod_{e\in S}t_e$ uses the
$-A$ entries for exactly these chords and the $K^{-1}$ entries on the
complement. The sign of the partial matching on $I$ is
$(-1)^{|E(G(D)[S])|}$. Moving $I$ ahead of its complement contributes
$(-1)^{\sum I-s(2s-1)}$, and the chosen $-A$ entries contribute $(-1)^s$.
By \eqref{eq:pfaffian-minor}, the complementary Pfaffian contributes
$(-1)^{\sum I^c}$. After division by $\Pf(K^{-1})$, all of these signs
except the crossing sign cancel. This proves the first identity.
Squaring it gives the determinant identity, since
$\det(K)\det(K^{-1}-A)=\det(I-KA)$.
\end{proof}

To read the cancellation in Figure~\ref{fig:cross}, retain both chords. A crossing interchanges the middle two endpoints, reversing the sign of the quadratic term. Retaining either chord alone leaves its coefficient unchanged. More generally, the identity records every induced intersection graph at once. This is
why the subsequent oscillator calculation depends only on $G(D)$ even
though the Weyl product is ordered by the endpoints of $D$.

\section{Formal Gaussian contractions and the oscillator}\label{sec:weyl}

\subsection{A formal Wick identity}
For a symmetric matrix $B$ define a functional on polynomials by
\begin{equation}
 \mathcal W_B(P)=
 \left.\exp\left(\frac12\partial^{\mathsf T}B\partial\right)P(x)\right|_{x=0}.
 \label{eq:wick}
\end{equation}
It is used coefficientwise on formal series. No positivity assumption
on $B$ is required.

\begin{lemma}\label{lem:gaussian}
For a symmetric matrix $Q$ whose entries have positive formal degree,
\begin{equation}
 \mathcal W_B\!\left(\exp\left(\frac12x^{\mathsf T}Qx\right)\right)
 =\det(I-BQ)^{-1/2},
 \label{eq:gaussian}
\end{equation}
where the right side has constant term one.
\end{lemma}
\begin{proof}
The definition gives formal integration by parts,
$\mathcal W_B(x_iP)=\sum_jB_{ij}\mathcal W_B(\partial_jP)$.
Insert a scalar parameter $u$, let
$Z(u)=\mathcal W_B(e^{u x^{\mathsf T}Qx/2})$, and let
$M_{ij}(u)=\mathcal W_B(x_ix_j e^{u x^{\mathsf T}Qx/2})$.
Integration by parts gives
\[
 M=BZ+uBQ M,\qquad
 M=(I-uBQ)^{-1}BZ.
\]
Consequently
\[
 \frac{Z'(u)}{Z(u)}
 =\frac12\tr\bigl(Q(I-uBQ)^{-1}B\bigr).
\]
Together with $Z(0)=1$, this uniquely determines
$Z(u)=\det(I-uBQ)^{-1/2}$ in formal series. Set $u=1$.
\end{proof}

\subsection{The rank-one normalization}
On $\C[z]$ take
\begin{equation}
 E=-\frac12\partial_z^2,\qquad
 F=\frac12z^2,\qquad
 H=-\frac12-z\partial_z.
 \label{eq:osc-representation}
\end{equation}
These operators satisfy the $\slie$ relations, and direct substitution
in \eqref{eq:killing} gives $c=-3/32$.
Write $p,q$ for the Weyl symbols of $\partial_z,z$, so $[p,q]_{\star}=1$.
The symbols of $E,F,H$ are $-p^2/2,q^2/2,-pq$. At two distinct endpoint
variables $x_i=(p_i,q_i)$ and $x_j=(p_j,q_j)$, the tensor \eqref{eq:killing}
therefore has symbol
\begin{equation}
 \Omega(x_i,x_j)=-\frac1{16}b_{ij}^2,
 \qquad b_{ij}=p_iq_j-q_ip_j.
 \label{eq:omega-symbol}
\end{equation}

For a product of endpoint symbols in their prescribed order, the Weyl
symbol at zero is obtained with the differential operator
\begin{equation}
 \left.\exp\left(\frac12\sum_{i<j}
 (\partial_{p_i}\partial_{q_j}-\partial_{q_i}\partial_{p_j})\right)\right|_{x_i=0}.
 \label{eq:moyal}
\end{equation}
For a direct verification, use exponential symbols $e^{u_ip_i+v_iq_i}$. The commutator of $u_i\partial_z+v_i z$ and $u_j\partial_z+v_jz$ is the scalar $u_iv_j-v_iu_j$. Multiplying the exponentials therefore contributes $\exp(\frac12\sum_{i<j}(u_iv_j-v_iu_j))$ to the Weyl symbol at zero. Coefficient extraction proves~\eqref{eq:moyal} for polynomials. In the notation of
\eqref{eq:wick}, its covariance is $B=\tfrac12K\otimes J$, where
\[
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Also
$\sum_e t_e b_{a_e b_e}=\tfrac12x^{\mathsf T}(A(\tvec)\otimes J)x$.
Since $J^2=-I$, Lemmas~\ref{lem:gaussian} and \ref{lem:pfaffian} give
\begin{align}
 \mathcal W_B\left(e^{\sum_e t_e b_{a_e b_e}}\right)
 &=\det\left(I+\tfrac12KA(\tvec)\right)^{-1}\nonumber\\
 &=F_{G(D)}(-\tvec/2)^{-2}.
 \label{eq:osc-generating}
\end{align}

The image of $w(D;c)$ in \eqref{eq:osc-representation} is the scalar
$w(D;-3/32)$. Its Weyl symbol is therefore constant. By
\eqref{eq:omega-symbol}, it equals
\begin{align}
 w(D;-3/32)
 &=\left(-\frac1{16}\right)^n
   \mathcal W_B\left(\prod_e b_{a_e b_e}^2\right)\nonumber\\
 &=\left(-\frac1{16}\right)^n(2!)^n
   [\prod_e t_e^2]F_{G(D)}(-\tvec/2)^{-2}\nonumber\\
 &=\left(-\frac1{32}\right)^n S_{-2}(G(D)).
 \label{eq:osc-proof}
\end{align}
The factors $2!$ arise from the exponential. Substituting $-t_e/2$
contributes $1/4$ for each chord. This proves the identification in
Theorem~\ref{thm:oscillator}. Its graph identities follow from
Theorem~\ref{thm:4T-family}.

\subsection{Higher rank}\label{pr:ranks}
Take coordinates $x=(p_1,\ldots,p_m,q_1,\ldots,q_m)$ and put
\[
 J_m=\begin{pmatrix}0&I_m\\-I_m&0\end{pmatrix}.
\]
For $A\in\spm$, the polynomial
\begin{equation}
 q_A(x)=-\frac12x^{\mathsf T}J_mAx
 \label{eq:moment-map}
\end{equation}
is quadratic, and $A\mapsto\Op(q_A)$ is an oscillator representation.
Indeed, the commutator of two Weyl-quantized quadratics is the
quantization of their Poisson bracket, and
$\{q_A,q_B\}=q_{[A,B]}$.

For $\beta(A,B)=4\tr(AB)$, the element representing the functional
$A\mapsto q_A(x)$ under $\beta$ is
\[
 R_x=-\frac18xx^{\mathsf T}J_m\in\spm.
\]
Hence the Weyl symbol of the Casimir tensor is
\begin{equation}
 \beta(R_x,R_y)
 =\frac1{16}\tr(xx^{\mathsf T}J_myy^{\mathsf T}J_m)
 =-\frac1{16}(x^{\mathsf T}J_my)^2.
 \label{eq:general-kernel}
\end{equation}
Thus the numerical normalization in \eqref{eq:omega-symbol} is unchanged.

The ordered Weyl contractions now have covariance
$\tfrac12K\otimes J_m$. Formula \eqref{eq:gaussian} becomes
\begin{equation}
 \mathcal W_B\left(e^{\sum_e t_e x_{a_e}^{\mathsf T}J_mx_{b_e}}\right)
 =\det\left(I+\tfrac12KA(\tvec)\right)^{-m}
 =F_{G(D)}(-\tvec/2)^{-2m}.
 \label{eq:general-generating}
\end{equation}
A central weight has constant Weyl symbol in this representation.
To see this directly, its symbol is invariant under the linear
symplectic action, because commutators with quadratics implement that
action exactly. A polynomial on the defining symplectic space invariant
under the symplectic group is constant. The group is transitive on its
nonzero vectors. The scalar is its value at zero.

Repeating \eqref{eq:osc-proof} gives
\[
 w_{m,\beta}^{\mathrm{osc}}(D)
 =(-1/32)^nS_{-2m}(G(D)).
\]
The Killing form of $\spm$ is $2(m+1)\tr(AB)$, as follows by taking the
trace of $\operatorname{ad}(A)\operatorname{ad}(B)$ on
$\spm\simeq\operatorname{Sym}^2(\C^{2m})$. For completeness, for diagonal
$A=\operatorname{diag}(a_1,\ldots,a_m,-a_1,\ldots,-a_m)$, the root
weights are $\pm2a_i$ and $\pm a_i\pm a_j$. Their squared sum is
$4(m+1)\sum_i a_i^2=2(m+1)\tr(A^2)$. Invariance and polarization give
the formula for all $A,B$. The Killing form is $(m+1)/2$ times $\beta$,
so its inverse tensor is $2/(m+1)$ times the inverse $\beta$ tensor.
This proves Theorem~\ref{thm:ranks}, including the one-chord value
obtained from $S_{-2m}(\bullet)=\binom{-2m}{2}=m(2m+1)$.

\section{The obstruction ideal and coefficient algebras}\label{sec:obstruction}

The external input for this section is a relation $C\in\ker\gamma$ with
\begin{equation}
 w(C;c)=p(c),
 \label{eq:certificate}
\end{equation}
from \cite[Proposition 2.1 and proof of Corollary 5.2]{FKPU}. Their certificate~\cite{Certificate} combines $3300$ graph four-term relations on nine vertices. Grouping by graph isomorphism leaves $5006$ intersection graphs. Choosing their indicated chord words gives $C$. The weighted sum of their polynomials is
\[
 c^4-\frac{41}{32}c^3+\frac{63}{256}c^2+\frac9{256}c=p(c).
\]
The relation counts and this sum were recomputed, including the intersection graphs and the individual chord polynomials by the Chmutov--Varchenko recurrence~\cite{CV}. The proof of the oscillator
extension in the preceding sections is independent of that certificate.

Let $\xi_r$ be a multiplicative graph extension at each $r\in\roots$.
Here $\xi_{-3/32}=\xi$, and $\xi_0(G)$ is one for the empty graph and
zero otherwise. For explicit formulas at the other values, if $M_G$ is
the adjacency matrix over $\F$, one can take
\begin{align}
 \xi_{3/8}(G)
 &=4^{-|V|}\sum_{U\subseteq V}
     (-1/2)^{|V\setminus U|}2^{\nullity(M_{G[U]})},
 \label{eq:known-pauli}\\
 \xi_1(G)
 &=2^{-|V|}\sum_{T\subseteq V}
     (-1)^{|T|}3^{\nullity(M_G+\operatorname{diag}(\one_T))}.
 \label{eq:known-adjoint}
\end{align}
These are the known Pauli and adjoint extensions
\cite{FK,YDJ,FKPU}. Their multiplicativity also follows from the block
diagonal formulas. Section~\ref{sec:pauli} identifies
\eqref{eq:known-pauli} with $8^{-|V|}S_3(G)$ directly.

\begin{proof}[Proof of Theorem~\ref{thm:ideal}]\label{pr:ideal}
The image $\mathcal I=w(\ker\gamma)$ is a complex vector subspace.
If $X\in\ker\gamma$, then multiplying $X$ by a one-chord diagram keeps
it in $\ker\gamma$ and multiplies its weight by $c$. Thus $\mathcal I$
is an ideal. Equation~\eqref{eq:certificate} implies $(p)\subseteq\mathcal I$.

For $X\in\ker\gamma$, every scalar extension gives
\[
 w(X;r)=\xi_r(\gamma X)=0\qquad(r\in\roots).
\]
The four roots are distinct, so $p$ divides $w(X;c)$. This gives the
reverse inclusion and proves \eqref{eq:ideal-equality}.

For a commutative coefficient algebra $B$, any extension at $a\in B$
annihilates the certificate, so it forces $p(a)=0$. Conversely, suppose
$p(a)=0$ and define the Lagrange idempotents
\begin{equation}
 e_r(a)=\prod_{s\in\roots\setminus\{r\}}\frac{a-s}{r-s}.
 \label{eq:idempotents}
\end{equation}
The polynomial identities modulo $p$ imply
$\sum_re_r(a)=1$, $e_r(a)e_s(a)=0$ for $r\ne s$, and $e_r(a)^2=e_r(a)$.
Then
\begin{equation}
 \Xi_a(G)=\sum_{r\in\roots}e_r(a)\xi_r(G)
 \label{eq:algebra-extension}
\end{equation}
is a graph four-term invariant. Orthogonality of the idempotents proves
multiplicativity. Interpolation modulo $p$ proves
$\Xi_a(G(D))=w(D;a)$. Taking $B=\C[c]/J$ and $a=c+J$ shows that
an extension exists precisely when $(p)\subseteq J$.

Finally, an extension of $L(w(D;c))$ forces $L$ to vanish on
$\mathcal I=(p)$. Thus $L$ factors through the four-dimensional
algebra $\C[c]/(p)$, whose dual basis is the set of evaluations at the
four roots. This gives \eqref{eq:linear-classification}. Conversely,
$\sum_r\alpha_r\xi_r$ is the required graph extension.
\end{proof}

\begin{corollary}[Rigidity of the Casimir parameter]\label{cor:rigidity}
Let $r\in\roots$. Over the dual numbers
$B=\C[\varepsilon]/(\varepsilon^2)$, the specialization
$c=r+u\varepsilon$ extends only when $u=0$. Every extendable
specialization over a local complex algebra has $c$ equal to one of the
four scalar roots. In particular, there is no nonconstant formal
one-parameter deformation of the Casimir value through an extendable
specialization.
\end{corollary}
\begin{proof}
For the dual numbers,
$p(r+u\varepsilon)=p'(r)u\varepsilon$, and $p'(r)\ne0$.
For a local algebra, the orthogonal idempotents in
\eqref{eq:idempotents} have exactly one nonzero member, which equals
one. Since $a=\sum_rr e_r(a)$, the parameter equals that root. Apply this
to $\C[[\varepsilon]]$ for the final assertion.
\end{proof}

The functional classification uses the same $L$ in every chord degree.
Degree-dependent rules such as $[c^{n-k}]$ for an $n$-chord diagram lie
outside its hypothesis. Also, it classifies which functionals extend. An individual extension may have additional freedom on graph classes
outside $\operatorname{im}\gamma$.

\section{Vertex recurrences}

\subsection{A degree-two identity for the whole polynomial family}
Let $x$ have exactly two neighbours $a,b$, and put $H=G-x$. Let $K$ be
obtained from $H$ by merging $a$ and $b$, cancelling parallel edges
modulo two, and deleting the resulting loop. Equivalently, add the
neighbourhood of $b$ to that of $a$ and delete $b$.

\begin{theorem}\label{thm:degree-two}
With $M(z)=z(z-1)/2$, one has
\begin{align}
 S_z(G)={}&(M(z)-6z+20)S_z(H)\nonumber\\
 &+(12-2z)S_z(H^{ab})+8(z-4)S_z(K).
 \label{eq:general-recursion}
\end{align}
In particular, the extension \eqref{eq:xi} satisfies
\begin{equation}
 \boxed{\displaystyle
 \xi(G)=-\frac{35}{32}\xi(H)-\frac12\xi(H^{ab})-\frac3{64}\xi(K).}
 \label{eq:osc-recursion}
\end{equation}
\end{theorem}
\begin{proof}
First let $z=r\ge4$ be an integer and fix the colours $A,B$ at $a,b$.
If $s=|A\mathbin\triangle B|$, summing the colour at $x$ gives
\begin{equation}
 \sum_{X\in\binom{[r]}2}(-1)^{|X\cap(A\mathbin\triangle B)|}
 =\binom{r-s}{2}+\binom{s}{2}-s(r-s)
 =\frac{(r-2s)^2-r}{2}.
 \label{eq:krawtchouk}
\end{equation}
For $j=|A\cap B|=0,1,2$, the corresponding $s$ is $4-2j$.
The three resulting values are represented by
\[
 M(r)-6r+20+(12-2r)(-1)^j+8(r-4)\one_{A=B}.
\]
The constant term contributes $S_r(H)$, the factor $(-1)^j$ toggles
$ab$, and the equality constraint $A=B$ merges the two vertices with
parallel edges cancelled. This proves \eqref{eq:general-recursion} at
all $r\ge4$, hence polynomially. Set $z=-2$ and account for the one- and
two-vertex differences in the prefactors $(-1/32)^{|V|}$ to obtain
\eqref{eq:osc-recursion}.
\end{proof}

Equation~\eqref{eq:osc-recursion} is the recurrence proposed in
\cite[Conjecture 4.2]{FKPU}, for the explicitly constructed extension.
Conjecture 4.2 quantifies over every extension. The calculation proves it for $\xi$ and leaves open the effect of changing the extension off $\operatorname{im}\gamma$.

The same colour sum with zero or one neighbour gives
\begin{equation}
 S_z(G\sqcup\bullet)=M(z)S_z(G),\qquad
 S_z(G)=\bigl(M(z)-4z+8\bigr)S_z(G-x)
 \label{eq:leaf}
\end{equation}
when $x$ is a leaf. Thus at rank one the isolated and leaf multipliers
are respectively $-3/32$ and $-19/32$.

\subsection{The Pauli recurrence in arbitrary degree}\label{sec:pauli}
Put $\varphi(G)=8^{-|V|}S_3(G)$. Identify its three colours with the
nonzero vectors of $\F^2$, equipped with
$\omega((u_1,u_2),(v_1,v_2))=u_1v_2+u_2v_1$. Then
\begin{equation}
 Z(G):=8^{|V|}\varphi(G)
 =\sum_{f:V\to\F^2\setminus\{0\}}
 (-1)^{\sum_{uv\in E}\omega(f(u),f(v))}.
 \label{eq:pauli-colors}
\end{equation}

\begin{lemma}\label{lem:pauli-identification}
The function $\varphi$ equals the known extension
\eqref{eq:known-pauli}. If $x$ has $k$ neighbours $N$ and $H=G-x$, let
$H^N$ toggle all edges with both endpoints in $N$. Then
\begin{equation}
 \varphi(G)=\frac18\varphi(H)+\frac{(-1)^k}{4}\varphi(H^N).
 \label{eq:pauli-local}
\end{equation}
\end{lemma}
\begin{proof}
Inclusion-exclusion on vertices assigned zero in the unrestricted
$\F^2$ sum gives
\[
 Z(G)=\sum_{U\subseteq V}(-1)^{|V\setminus U|}
 \sum_{u,v\in\F^U}(-1)^{u^{\mathsf T}M_{G[U]}v}
 =\sum_{U\subseteq V}(-1)^{|V\setminus U|}
 2^{|U|+\nullity(M_{G[U]})}.
\]
Dividing by $8^{|V|}$ proves the identification.

Let $q(u_1,u_2)=u_1+u_2+u_1u_2$. Its polarization is $\omega$ and it
is one on every nonzero vector. For fixed neighbour colours
$a_1,\ldots,a_k$, write $s=\sum_i a_i$ and
$Q_N=\sum_{i<j}\omega(a_i,a_j)$. Then $q(s)=k+Q_N$ in $\F$, and
\[
 \sum_{a\ne0}(-1)^{\omega(a,s)}
 =4\one_{s=0}-1=1+2(-1)^k(-1)^{Q_N}.
\]
The factor $(-1)^{Q_N}$ toggles all edges within $N$, giving
\eqref{eq:pauli-local}.
\end{proof}

For $k\ge1$, choose $a_1\in N$. Starting from $H$, add the row and
column of $a_1$ to those of every vertex in $N\setminus\{a_1\}$ over
$\F$, then delete $a_1$. Denote the resulting graph by $K$. Apply the
same operation to $H^N$ to obtain $K'$. The diagonal stays zero.

\begin{theorem}[Pauli vertex recurrence]\label{thm:pauli}
For every graph and every vertex $x$ of degree $k\ge1$,
\begin{align}
 \varphi(G)={}&-\frac58\varphi(H)
 +\frac{(-1)^{k+1}}2\varphi(H^N)\nonumber\\
 &+\frac3{32}\left((-1)^k\varphi(K')+\varphi(K)\right).
 \label{eq:pauli-conjecture}
\end{align}
This proves the recurrence in \cite[Conjecture 3.1]{FKPU}.
\end{theorem}
\begin{proof}\label{pr:pauli}
We first show the unnormalized identity
\begin{equation}
 Z(H)+(-1)^kZ(H^N)=Z(K)+(-1)^kZ(K').
 \label{eq:pauli-elimination}
\end{equation}
For a colouring of $H$, the left side weights it by
$1+(-1)^{k+Q_N}=2\one_{\sum_i a_i=0}$. Under this constraint,
$a_1=\sum_{i=2}^ka_i$. This value must be nonzero. Substitute it into
the edge-sign exponent. The resulting exponent is exactly the one for
$K$, since each remaining neighbour has received the row and column of
$a_1$. The new colours $a_2,\ldots,a_k$ remain nonzero.

The same row and column additions transform the edge toggles within
$N$ into all edge toggles within $N\setminus\{a_1\}$. Thus $K'$ is
obtained from $K$ by those toggles. If
$Q'=\sum_{2\le i<j\le k}\omega(a_i,a_j)$, then
\[
 1+(-1)^k(-1)^{Q'}
 =2\one_{\sum_{i=2}^ka_i\ne0},
\]
because $q(\sum_{i=2}^ka_i)=k-1+Q'$. This gives the constraint
from eliminating $a_1$, proving \eqref{eq:pauli-elimination}.
For $k=1$ both sides vanish.

After normalization, \eqref{eq:pauli-elimination} is
\[
 8\bigl(\varphi(H)+(-1)^k\varphi(H^N)\bigr)
 =\varphi(K)+(-1)^k\varphi(K').
\]
Insert this relation into \eqref{eq:pauli-local} and collect coefficients. This
gives \eqref{eq:pauli-conjecture}.
\end{proof}

\section{Computing the coefficient}

For $H(\tvec)=F_G(\tvec)^z=\sum_ah_a\tvec^a$, the identity
$F_G\partial_iH=zH\partial_iF_G$ gives, whenever $a_i>0$,
\begin{equation}
 a_i h_a=
 \sum_{\varnothing\ne S\subseteq\supp a}
 \bigl((z+1)\one_{i\in S}-a_i\bigr)
 (-1)^{|E(G[S])|}h_{a-\one_S}.
 \label{eq:coefficient-recurrence}
\end{equation}
Starting with $h_0=1$, use this only on
$a\in\{0,1,2\}^{|V|}$. It computes $S_z(G)$ with $O(3^{|V|})$ storage
and $O(|V|3^{|V|}+5^{|V|})$ field operations.

A separate calculation contracts \eqref{eq:killing} on monomials. With
$e=-\partial_z^2$, $f=z^2$, $h=-(1+2z\partial_z)$, it uses
\[
 32\Omega=2(e\otimes f+f\otimes e)+h\otimes h.
\]
All arithmetic is integral after multiplying an $n$-chord weight by
$32^n$. A second Weyl contraction evaluates the kernel
\eqref{eq:general-kernel} for higher ranks. Both calculations are independent of the formal-power coefficient recurrence.

The recorded calculations compare all 1070 ordered endpoint pairings
through five chords, and twenty seeded words with six through ten
chords. They also check 375 additional starting monomial degrees,
270 evaluations of the determinant identity, and 34 direct
higher-rank Weyl contractions. On all labelled graphs through five
vertices, there are 42600 ordered four-term checks at parameters $-2$
and $-4$, together with 2328 degree-two recurrence checks and 10088
Pauli vertex-recurrence checks. Positive integral parameters give
152 independent Clifford sums. These are finite checks of the
formulas. The all-size results follow from the proofs above.

\section{Uniqueness beyond intersection graphs}
The root condition on $c$ concerns the image of the intersection-graph map. A linear functional vanishing on that image could change the extension without changing any chord value.
\begin{question}
Is the intersection-graph map $\gamma\colon\mathcal A\to\mathcal G$ surjective in every degree?
\end{question}
Equivalently, do values on chord diagrams determine a linear graph four-term invariant on every finite graph? A positive answer would extend the rank-one recurrence in~\eqref{eq:osc-recursion} to every extension as in \cite[Conjecture 4.2]{FKPU}.

\end{document}